\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage[varbb]{newpxmath}
\usepackage{mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5 <6-8>rsfs7 <8->rsfs10}{}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{fadings}
\usepackage[letterpaper,textwidth=5.7in,textheight=8.7in,centering,footskip=24pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,50,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\crefformat{equation}{#2(#1)#3}
\Crefformat{equation}{#2(#1)#3}
\usepackage{etoolbox}

\makeatletter
\def\@settitle{\begin{center}\normalfont\LARGE\bfseries
  \setbox\z@\hbox{\@title}\ifdim\wd\z@>.97\textwidth\fontsize{15}{19}\selectfont\fi
  \@title\end{center}}
\def\@setauthors{\vskip12\p@\begin{center}\normalfont\large\authors\par\vskip7\p@
  \normalfont\small\authoraffiliations\end{center}}
\def\@setabstracta{\ifvoid\abstractbox\else\skip@28\p@\advance\skip@-\lastskip
  \advance\skip@-\baselineskip\vskip\skip@\box\abstractbox\prevdepth\z@\fi}
\renewcommand\section{\@startsection{section}{1}{\z@}{2.2\linespacing\@plus.6\linespacing}{1.1\linespacing}{\normalfont\fontsize{13}{16}\selectfont\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{1.6\linespacing\@plus.4\linespacing}{.8\linespacing}{\normalfont\fontsize{11.5}{14}\selectfont\bfseries}}
\def\@captionfont{\normalfont\small}
\def\@seccntformat#1{\csname the#1\endcsname\hskip.8em\relax}
\patchcmd{\@maketitle}{34\p@}{20\p@}{}{\PackageWarning{main}{Could not patch maketitle}}
\makeatother

\apptocmd{\thebibliography}{\raggedright}{}{\PackageWarning{main}{Could not patch thebibliography}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\capa}{cap}
\DeclareMathOperator{\dem}{dem}

\begin{document}

\title{A Constant-Factor Approximation for Planar Sparsest Cut}

\author{Sichen Wang}
\newcommand{\authoraffiliations}{%
\begin{tabular}{@{}r@{\quad}l@{}}
Shenzhen MSU-BIT University, Shenzhen, China&\texttt{wsc@smbu.edu.cn}\\
The Chinese University of Hong Kong, Shenzhen, China&\texttt{sichenwang@cuhk.edu.cn}
\end{tabular}}
\hypersetup{pdftitle={A Constant-Factor Approximation for Planar Sparsest Cut},pdfauthor={Sichen Wang}}

\begin{abstract}
We give a deterministic polynomial-time algorithm that approximates sparsest cut on planar graphs within a constant factor, for arbitrary edge capacities and arbitrary demands between pairs of vertices. Previously, the best factor achieved in polynomial time was the $O(\sqrt{\log n})$ obtained by Rao in 1999, and a constant factor was known only in quasi-polynomial time. Constant-distortion embeddings of planar graph metrics into $\ell_1$ are known to exist, and our proof also yields a deterministic polynomial-time algorithm that computes them.

\end{abstract}

\maketitle

\section{Introduction}

Sparsest cut is a basic problem of graph partitioning, and its study made metric embeddings a central tool of approximation algorithms. Given a graph whose edges have capacities and whose pairs of vertices have demands, the goal is to find a cut that minimizes the ratio of the capacity it cuts to the demand it separates. The classical approach solves the metric relaxation, a linear program whose solutions are metrics on the vertices and whose dual is a multicommodity flow problem, and rounds an optimal metric through an embedding into $\ell_1$. Linial, London and Rabinovich~\cite{LLR95} and Aumann and Rabani~\cite{AR98} showed that this rounding loses at most the $\ell_1$ distortion of the metric, which gives an $O(\log n)$-approximation on every graph with $n$ vertices. If the Unique Games Conjecture holds, approximating sparsest cut within any constant factor on all graphs is NP-hard~\cite{CKKRS06,KV15}, and the question becomes which graphs admit one. Gupta, Newman, Rabinovich and Sinclair~\cite{GNRS04} showed that this is a question about embeddings: for every connected graph, the largest integrality gap of the relaxation over all capacities and demands equals the largest $\ell_1$ distortion of its shortest-path metrics over all edge lengths~\cite[Theorem~3.2]{GNRS04}. They conjectured that this distortion is bounded by a constant on all planar graphs and, more generally, on every family of graphs that excludes a fixed minor. Planar graphs are the most studied case of this conjecture.

For uniform demands, polynomial-time constant-factor algorithms on planar graphs have long been known~\cite{PP93,Rao92,ACK20}. For arbitrary demands, Rao~\cite{Rao99} rounded through an embedding into Euclidean space and obtained the factor $O(\sqrt{\log n})$, the best achieved in polynomial time before this work. No embedding into Euclidean space can do better, because series-parallel graphs already require distortion $\Omega(\sqrt{\log n})$ there~\cite{NR03}. Cohen-Addad, Gupta, Klein and Li~\cite{CGKL21} gave a randomized $(2+\varepsilon)$-approximation in quasi-polynomial time and noted that a constant factor in polynomial time remained open.

The conjecture of Gupta et al.\ for planar graphs was proved in~\cite{Ope26}: the shortest-path metric of every connected planar graph embeds into $\ell_1$ with constant distortion. The optimum can therefore be estimated within a constant factor by solving the relaxation. To find a cut in this way, however, one has to round the solution, and the usual rounding needs the embedding itself, for the edge lengths that the relaxation gives. The proof in~\cite{Ope26} obtains the embedding as a weighted sum over all outcomes of a random multiscale construction. Turning this proof into an algorithm meets two obstacles. The construction takes a space that realizes the metric, divides it into regions and refines the regions at every step, so it is not clear that even one outcome can be computed in polynomial time. If it can, sampling gives a randomized algorithm, but a deterministic one must still find a good outcome among exponentially many. Can a cut whose sparsity is within a constant factor of the optimum be found in polynomial time on every planar graph?

We show that such a cut can be found deterministically. Let $G=(V,E)$ be a graph with capacities $\capa\colon E\to\mathbb Q_{\ge0}$ and demands $\dem\colon\binom V2\to\mathbb Q_{\ge0}$. For $S\subseteq V$, let $\capa(S)$ be the total capacity of the edges with exactly one end in $S$ and $\dem(S)$ the total demand of the pairs with exactly one element in $S$. If $\dem(S)>0$, the \emph{sparsity} of $S$ is $\Phi(S)=\capa(S)/\dem(S)$. Graphs in this paper are finite and may have loops and parallel edges, and polynomial time refers to the binary encoding of the input.

\begin{theorem}\label{thm:main}
There are an absolute constant $C$ and a deterministic polynomial-time algorithm with the following property. Given a planar graph $G=(V,E)$ with capacities $\capa\colon E\to\mathbb Q_{\ge0}$ and demands $\dem\colon\binom V2\to\mathbb Q_{\ge0}$ that are not all zero, it outputs a set $S\subseteq V$ with $\dem(S)>0$~and
\[
  \Phi(S)\le C\min\{\Phi(U):U\subseteq V,\ \dem(U)>0\}.
\]
\end{theorem}

Theorem~\ref{thm:main} gives the first polynomial-time constant-factor approximation for sparsest cut with arbitrary demands on planar graphs. The embeddings whose existence is proved in~\cite{Ope26} can also be computed, deterministically and in polynomial time (Corollary~\ref{cor:embedding}).

\subsection{Overview}

The algorithm takes the edge lengths given by the relaxation and runs on them a modified version of the random construction that proves the embedding theorem, fixing the random choices one at a time. It outputs the sparsest of the cuts obtained. Its correctness rests on Proposition~\ref{prop:core}, from which both results follow. Given a connected planar graph with edge lengths and nonnegative weights on the pairs of vertices, the algorithm of the proposition computes a \emph{cut measure}, a family of cuts with nonnegative weights. Every pair is separated by cuts of total weight at most its distance, and the weighted sum of these separations over the pairs is at least a constant fraction of the weighted sum of the distances. For sparsest cut, the weights are the demands and the edge lengths come from an optimal solution of the relaxation, and averaging over the family shows that one of its cuts has sparsity within a constant factor of the optimum (Section~\ref{sec:cut-measures}). For the embedding, the proposition is applied in $O(\log n)$ rounds whose weights favor the pairs that have been separated least so far.

The construction of~\cite{Ope26} produces such a cut measure at random, in the sense that the upper bound holds for every run and the lower bound in expectation. A \emph{run}, one execution of the construction, processes a sequence of distance scales that are a large constant factor apart, from the coarsest to the finest. At every moment a space that realizes the metric of the graph is divided into \emph{regions}, and each region has a function, its \emph{field}. The run also defines a cut measure, in which two vertices of one region are separated by at least a constant multiple of the difference of their field values. The step at a given scale divides the space at random heights, the height of a vertex being its distance from a fixed root, and makes random changes on parts of the space of about that size. In the main kind of change, the new field on such a part is formed by maxima and minima from several candidate functions, the old field among them, and the points at which it takes the value of a new candidate form new regions.

The pairs whose distance is about the scale of a step are handled at that step. If a small ball around such a pair still lies in one region when the step begins, the pair is separated by a constant fraction of its distance with constant probability, and later steps erase at most a small part of this separation. Coarser steps may split the ball, but a step does so only with probability $O(\rho)$, where $\rho$ is the ratio of the radius of the ball to the scale of the step. Since consecutive scales are far apart, the ball survives all coarser steps with probability at least one half. The scales are split into a bounded number of such sequences, and a run processes one of them, chosen at random. It therefore handles every pair with constant probability and satisfies Proposition~\ref{prop:core} in expectation. Two questions remain: whether a run can be computed in polynomial time, and how to choose a good run without randomness.

A run can be computed step by step as long as its regions keep polynomially many pieces, but every step refines them. Grouping the pairs by the order of magnitude of their distances reduces Proposition~\ref{prop:core} to graphs whose edge lengths lie within a factor $n^3$ of each other, since in each group the edges much longer than the distances of the group can be capped and those much shorter contracted (Section~\ref{sec:cut-measures}). A run then has $O(\log n)$ steps. If a set that a step changes could meet many old regions, every step could multiply the number of pieces of the regions by a polynomial factor, which over $O(\log n)$ steps gives only a quasi-polynomial bound. This never happens, because every set that a step changes lies inside a single region of the previous step. There the old field is a single function of one of a few explicit kinds, such as a constant plus or minus a distance. It stays that simple because a comparison of candidates creates new regions rather than a more complicated field. One of these kinds is not piecewise linear, and we replace it by one that is. Then the number of linear pieces of the old field is bounded in terms of the size of the graph alone, whatever the history of the run, so each step adds only polynomially many new pieces (Lemmas~\ref{lem:additive} and~\ref{lem:run}). The cuts of a run depend on a real number and a vector of signs. The construction introduces a new sign for many of the regions, so there may be exponentially many sign vectors. We introduce only one new sign per step, and then a run has polynomially many cuts and its cut measure can be read off exactly (Lemma~\ref{lem:measure}).

Repeating random runs until one separates enough already gives a Las Vegas algorithm, since the separations of a run never exceed the distances and are large in expectation. To make it deterministic, we fix the random choices one at a time by the method of conditional expectations. This needs a computable lower bound on the probability that a pair is separated, given the choices made so far. For a pair of the current scale, we use the probability of a simple event that guarantees the separation. We let a step place all the parts on which it acts with the same few random choices, instead of separate ones for different parts of the space, and then the pair is separated as soon as a few discrete choices of the step take suitable values (Lemma~\ref{lem:success}). For a pair of a later scale the difficulty is that its small ball must first survive every step until its own, and these steps have too many outcomes to enumerate.

A step splits the ball only if one of the random heights at which it divides the space lies near the center, or if two candidates take close values there. The probability of the first event is explicit. For the second, every candidate other than the old field is shifted by a random noise of its own, and the comparison of two candidates is decided when the later of their noises is drawn. Given all choices made before that noise, the two values come close with probability at most a fixed bound (Lemma~\ref{lem:candidates}). A pessimistic estimator~\cite{Rag88} can therefore count the pairs of the current scale by their probability of success and charge each later pair with the probability of the first event and, for each comparison, with this bound until it is decided and with its outcome afterwards. The estimator does not decrease in expectation, so every choice can be made without lowering it. At the start it is a constant fraction of the weighted sum of the distances, and at the end it counts only pairs separated by a constant fraction of their distance.

\subsection{Related Work}

On general graphs, Leighton and Rao~\cite{LR99} gave an $O(\log n)$-approximation for uniform demands, and semidefinite programming improved the factors to $O(\sqrt{\log n})$ for uniform demands~\cite{ARV09} and to $O(\sqrt{\log n}\,\log\log n)$ for arbitrary demands~\cite{ALN08}. On planar graphs, constant bounds came first under restrictions, which later work relaxed. Gupta et al.~\cite{GNRS04} restricted the graph, embedding series-parallel and outerplanar graphs with constant distortion. For series-parallel graphs the optimal distortion is now known to be $2$~\cite{CJLV08,LR10}, and the bound for outerplanar graphs extends to graphs of bounded outerplanarity, with distortion at first exponential~\cite{CGNRS06} and then polynomial~\cite{CCELV26} in the outerplanarity. When the demands are restricted instead, the integrality gap of the relaxation is $1$ if all demand pairs lie on one face~\cite{OS81}. With demand pairs on several faces, the gap is bounded by a function of the number of faces, which was improved from linear~\cite{CSW13} to logarithmic~\cite{KLR19} and to the square root of the logarithm~\cite{Fil25}, and the gap is constant whenever the two ends of every demand pair share a face~\cite{Kum25}. Without any restriction, a constant bound for all planar graphs was proved in~\cite{Ope26}, and Kim~\cite{Kim26} extended it to every family that excludes~a~fixed~minor.

A second line of work strengthens the relaxation instead of embedding its metric. Chlamt\'a\v{c}, Krauthgamer and Raghavendra~\cite{CKR10} used the Sherali--Adams hierarchy to obtain a factor depending only on the treewidth of the graph. Gupta, Talwar and Witmer~\cite{GTW13} improved it to $2$, in time polynomial for every fixed treewidth, and showed that approximating sparsest cut within any factor smaller than $17/16$ is NP-hard already on series-parallel graphs. Cohen-Addad, M\"omke and Verdugo~\cite{CMV24} obtained the factor $2$ in fixed-parameter time. These algorithms are not polynomial on general planar graphs, whose treewidth can be of order $\sqrt n$. On planar graphs, Cohen-Addad et al.~\cite{CGKL21} combined a patching lemma, which shows that a near-optimal cut has a structured form, with a linear program over such structured solutions in the style of~\cite{CKR10,GTW13}, and obtained their quasi-polynomial $(2+\varepsilon)$-approximation.

For uniform demands the problem is much easier on planar graphs, because the demand that a cut separates depends only on the numbers of vertices on its two sides. Planar duality reduces it to a question about cycles in the dual graph, on which the algorithms of~\cite{PP93,Rao92,ACK20} are based. With arbitrary demands the separated demand depends on which pairs a cut separates, and this structure is lost.

\section{Cut Measures}\label{sec:cut-measures}

Theorem~\ref{thm:main} and Corollary~\ref{cor:embedding} below both follow from one statement about weighted families of cuts. A \emph{cut measure} on a finite set $V$ is a finite family $\mathcal S$ of subsets of $V$ together with weights $\mu\colon\mathcal S\to\mathbb Q_{\ge0}$. The distance it assigns to two points $x,y\in V$ is the total weight of the sets in $\mathcal S$ that separate them,
\[
  d_\mu(x,y)=\sum_{S\in\mathcal S}\mu(S)\,\lvert 1_S(x)-1_S(y)\rvert.
\]
For a connected graph $G$ with nonnegative edge lengths, $d_G$ denotes the shortest-path pseudometric on its vertices.

\begin{proposition}\label{prop:core}
There are a constant $\gamma>0$ and a deterministic polynomial-time algorithm with the following property. Given a connected planar graph $G=(V,E)$ with nonnegative rational edge lengths and nonnegative rational weights $w_{xy}$ on the pairs $\{x,y\}$ of distinct vertices, it outputs a cut measure $\mu$ on $V$ with
\[
  d_\mu\le d_G\qquad\text{and}\qquad\sum_{\{x,y\}}w_{xy}\,d_\mu(x,y)\ge\gamma\sum_{\{x,y\}}w_{xy}\,d_G(x,y).
\]
\end{proposition}

Since $d_\mu$ satisfies the triangle inequality, the first condition holds as soon as the two ends of every edge are separated by total weight at most its length. The second condition asks for separation only on average over the pairs, weighted by $w$, and an average of this kind is exactly what rounding the metric relaxation of sparsest cut requires. For a graph $G=(V,E)$ with capacities and demands, not all demands zero, this relaxation is the linear program
\begin{equation}\label{eq:lp}
  \lambda^*=\min\Bigl\{\sum_{e=uv\in E}\capa(e)\,\delta(u,v)\ :\ \sum_{\{x,y\}}\dem(x,y)\,\delta(x,y)\ge1\Bigr\},
\end{equation}
where $\delta$ ranges over the pseudometrics on $V$.
For every $U\subseteq V$ with $\dem(U)>0$, the pseudometric $\lvert1_U(x)-1_U(y)\rvert/\dem(U)$ is feasible and has objective value $\Phi(U)$, so $\lambda^*\le\min_U\Phi(U)$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The algorithm solves \eqref{eq:lp}, applies Proposition~\ref{prop:core} with the demands as weights and with the edge lengths given by an optimal solution, and outputs, among the sets of positive demand in the resulting cut measure, one of least sparsity.

The program \eqref{eq:lp} has one variable for each pair of vertices and polynomially many constraints, all with rational coefficients of polynomial encoding length. It is feasible and its objective is nonnegative, so it has an optimal solution. The ellipsoid method computes an optimal solution $\delta$ in polynomial time~\cite{Kha79}, and in particular $\delta$ has polynomial encoding length.

Proposition~\ref{prop:core} needs a connected graph, and adding an edge between two connected components of a planar graph keeps it planar. We may therefore join the components of $G$ by new edges and obtain a connected planar graph $G^+$ on $V$. Give each edge of $G^+$ with ends $u$ and $v$ the length $\delta(u,v)$. The resulting shortest-path pseudometric satisfies $d_{G^+}(u,v)\le\delta(u,v)$ for the ends $u,v$ of every edge, and $d_{G^+}\ge\delta$ because $\delta$ satisfies the triangle inequality.

Apply Proposition~\ref{prop:core} to $G^+$ with the weights $w_{xy}=\dem(x,y)$. It returns a cut measure $\mu$ on $V$, with family $\mathcal S$, such that $d_\mu\le d_{G^+}$ and
\[
  \sum_{\{x,y\}}\dem(x,y)\,d_\mu(x,y)\ge\gamma\sum_{\{x,y\}}\dem(x,y)\,d_{G^+}(x,y)\ge\gamma\sum_{\{x,y\}}\dem(x,y)\,\delta(x,y)\ge\gamma,
\]
the last two steps by $d_{G^+}\ge\delta$ and the constraint of \eqref{eq:lp}.
On every edge $uv$ of $G$ we have $d_\mu(u,v)\le d_{G^+}(u,v)\le\delta(u,v)$, and $\sum_{e=uv\in E}\capa(e)\,\delta(u,v)=\lambda^*$. Exchanging the order of summation therefore gives
\[
  \sum_{S\in\mathcal S}\mu(S)\capa(S)=\sum_{e=uv\in E}\capa(e)\,d_\mu(u,v)\le\lambda^*
  \qquad\text{and}\qquad
  \sum_{S\in\mathcal S}\mu(S)\dem(S)\ge\gamma.
\]

By the second relation, some set of the cut measure has positive demand, so the output $S_*$ is defined. Every $S\in\mathcal S$ satisfies $\mu(S)\capa(S)\ge\Phi(S_*)\,\mu(S)\dem(S)$, trivially when $\dem(S)=0$, so the two relations give
\[
  \Phi(S_*)\ \le\ \frac{\sum_{S\in\mathcal S}\mu(S)\capa(S)}{\sum_{S\in\mathcal S}\mu(S)\dem(S)}\ \le\ \gamma^{-1}\lambda^*\ \le\ \gamma^{-1}\min_U\Phi(U).
\]
Every step takes polynomial time. This proves Theorem~\ref{thm:main} with $C=1/\gamma$.
\end{proof}

Applying Proposition~\ref{prop:core} repeatedly, with weights that decrease on the pairs already separated well, yields cuts that together separate every pair by a constant fraction of its distance, and these cuts give an embedding into $\ell_1$.

\begin{corollary}\label{cor:embedding}
There are a constant $C$ and a deterministic polynomial-time algorithm that, given a connected planar graph $G=(V,E)$ with positive rational edge lengths, outputs, for some $D$, vectors $f(v)\in\mathbb Q^D$, $v\in V$, with
\[
  d_G(x,y)\le\|f(x)-f(y)\|_1\le C\,d_G(x,y)\qquad(x,y\in V).
\]
\end{corollary}

\begin{proof}
Decreasing $\gamma$ keeps Proposition~\ref{prop:core} true, so we may assume that $1/\gamma$ is an integer. Let $d=d_G$ and $n=|V|$, and assume $n\ge2$, the case $n=1$ being trivial. Let $\mathcal P$ be the set of pairs of distinct vertices, all of which are at positive distance.

Start with $\theta_1\equiv1$ on $\mathcal P$ and let $T=\lceil16\gamma^{-1}\log_2n\rceil$. For $\tau=1,\dots,T$, apply Proposition~\ref{prop:core} with the weights $\theta_\tau(x,y)/d(x,y)$. It returns a cut measure $\mu_\tau$, with family $\mathcal S_\tau$, such that $d_{\mu_\tau}\le d$ and
\begin{equation}\label{eq:round}
  \sum_{\{x,y\}\in\mathcal P}\theta_\tau(x,y)\,\frac{d_{\mu_\tau}(x,y)}{d(x,y)}\ \ge\ \gamma\sum_{\{x,y\}\in\mathcal P}\theta_\tau(x,y).
\end{equation}
Then put $\theta_{\tau+1}=\theta_\tau\bigl(1-\tfrac12\lfloor d_{\mu_\tau}/d\rfloor_{\gamma/2}\bigr)$ on $\mathcal P$, where $\lfloor t\rfloor_{\gamma/2}$ denotes the largest multiple of $\gamma/2$ that is at most $t$. After the $T$ rounds, the algorithm outputs the vectors
\[
  f(v)=\Bigl(\frac{8}{\gamma T}\,\mu_\tau(S)\,1_S(v)\Bigr)_{1\le\tau\le T,\ S\in\mathcal S_\tau}\qquad(v\in V).
\]

The rounding to multiples of $\gamma/2$ keeps the running time polynomial. The output of Proposition~\ref{prop:core} may be polynomially longer than its input, and without the rounding, compounding this growth over the $T$ rounds would give no polynomial bound on the weights. Since $1/\gamma$ is an integer, each factor $1-\frac12\lfloor t\rfloor_{\gamma/2}$ with $t\in[0,1]$ is a multiple of $\gamma/4$ between $1/2$ and $1$, so $\theta_\tau(x,y)$ is a multiple of $(\gamma/4)^{\tau-1}$ in $(0,1]$, whatever the earlier outputs were. Every call therefore has input of polynomial size, and there are $T=O(\log n)$ calls, so the algorithm runs in polynomial time.

To bound the distortion, we compare the total weight $\Theta_\tau=\sum_{\mathcal P}\theta_\tau$, which decreases geometrically, with the weight of a single pair, which decreases only in the rounds whose cuts separate it. Indeed $\lfloor t\rfloor_{\gamma/2}>t-\gamma/2$, so \eqref{eq:round} gives $\sum_{\mathcal P}\theta_\tau\lfloor d_{\mu_\tau}/d\rfloor_{\gamma/2}\ge\frac\gamma2\Theta_\tau$, hence $\Theta_{\tau+1}\le(1-\frac\gamma4)\Theta_\tau$. Since $\Theta_1\le n^2$ and $1-x\le e^{-x}\le2^{-x}$,
\[
  \Theta_{T+1}\le\Bigl(1-\frac\gamma4\Bigr)^{T}n^2\le2^{-\gamma T/4}\,n^2.
\]
On the other hand, round $\tau$ multiplies $\theta_\tau(x,y)$ by $1-t/2$ with $t=\lfloor d_{\mu_\tau}(x,y)/d(x,y)\rfloor_{\gamma/2}\in[0,1]$, and $1-t/2\ge2^{-t}$ for $0\le t\le1$ because $2^{-t}$ is convex and the two sides agree at $t=0$ and $t=1$. Hence $\theta_{T+1}(x,y)\ge2^{-\sum_\tau\lfloor d_{\mu_\tau}(x,y)/d(x,y)\rfloor_{\gamma/2}}$ for every pair, and \mbox{$\theta_{T+1}(x,y)\le \Theta_{T+1}$ gives}
\[
  \sum_{\tau=1}^{T}\frac{d_{\mu_\tau}(x,y)}{d(x,y)}\ \ge\ \sum_{\tau=1}^{T}\Bigl\lfloor\frac{d_{\mu_\tau}(x,y)}{d(x,y)}\Bigr\rfloor_{\gamma/2}\ \ge\ \frac{\gamma T}{4}-2\log_2n\ \ge\ \frac{\gamma T}{8},
\]
the last step by the choice of $T$. Since $\|f(x)-f(y)\|_1=\frac{8}{\gamma T}\sum_\tau d_{\mu_\tau}(x,y)$ and $d_{\mu_\tau}\le d$, it follows that $d(x,y)\le\|f(x)-f(y)\|_1\le\frac8\gamma\,d(x,y)$. This proves Corollary~\ref{cor:embedding} with $C=8/\gamma$.
\end{proof}

Sections~\ref{sec:construction} to~\ref{sec:choosing} give an algorithm whose running time is polynomial in the input size and in the ratio between the largest and the smallest edge length. Grouping the pairs by the order of magnitude of their distance reduces Proposition~\ref{prop:core} to graphs in which this ratio is bounded by a polynomial in $n$.

\begin{proposition}\label{prop:bounded}
There are a constant $\gamma_0>0$ and a deterministic algorithm with the following property. Given a connected planar graph $G=(V,E)$ with $n\ge2$ vertices, a rational $\Delta\ge1$, rational edge lengths in $[1,\Delta]$, and nonnegative rational weights $w_{xy}$ on the pairs $\{x,y\}$ of distinct vertices, it outputs a cut measure $\mu$ on $V$ with
\[
  d_\mu\le d_G\qquad\text{and}\qquad\sum_{\{x,y\}}w_{xy}\,d_\mu(x,y)\ge\gamma_0\sum_{\{x,y\}}w_{xy}\,d_G(x,y),
\]
in time polynomial in the input size and $\Delta$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:core} from Proposition~\ref{prop:bounded}]
For a group of pairs of comparable distance, edge lengths far above the distances of the group can be capped and edges much shorter than these distances can be contracted. This changes the distances of the group by at most a factor of two and leaves a graph whose edge lengths have ratio at most $n^3$, to which Proposition~\ref{prop:bounded} applies. The algorithm outputs the sum of the cut measures obtained for all groups, divided by a constant, and this loses only another~constant~factor.

Let $d=d_G$ and $n=|V|$. If $n=1$, the empty cut measure suffices, so let $n\ge2$. For an integer $j$, let the group $\mathcal P_j$ consist of the pairs with $n^j\le d(x,y)<n^{j+1}$. Every pair at positive distance lies in exactly one group, so at most $\binom n2$ groups are nonempty, and their indices $j$ are found by comparing the distances with powers of $n$.

Fix $j$ with $\mathcal P_j\ne\varnothing$. Replace every edge length $\ell$ by $\min\{\ell,n^{j+1}\}$, and then replace by zero every length smaller than $n^{j-2}$. Let $d_j$ be the shortest-path pseudometric of the new lengths. For every pair $\{x,y\}$,
\begin{equation}\label{eq:dj}
  d_j(x,y)\ \ge\ \min\{d(x,y),n^{j+1}\}-n^{j-1}.
\end{equation}
To see this, take a path from $x$ to $y$ that is shortest for the new lengths and simple in $G$, so that it has at most $n-1$ edges. If the path uses an edge whose length was capped, the new length of the path is at least $n^{j+1}$. Otherwise the length of each of its edges decreased by less than $n^{j-2}$, and its old length is at least $d(x,y)$, so its new length is at least $d(x,y)-(n-1)n^{j-2}\ge d(x,y)-n^{j-1}$.

For a pair in $\mathcal P_j$ we have $n^j\le d(x,y)<n^{j+1}$, so \eqref{eq:dj} gives
\begin{equation}\label{eq:dj-lower}
  d_j(x,y)\ \ge\ d(x,y)-n^{j-1}\ \ge\ \Bigl(1-\frac1n\Bigr)d(x,y)\ \ge\ \frac12\,d(x,y)\ >\ 0.
\end{equation}
Contracting the edges of length zero gives a connected planar graph $G_j$ whose vertices are classes of vertices of $G$, whose edge lengths lie in $[n^{j-2},n^{j+1}]$, and in which the distance between the classes of $x$ and $y$ is $d_j(x,y)$. By \eqref{eq:dj-lower}, the two vertices of a pair in $\mathcal P_j$ lie in different classes, so we may give each pair of classes the weight $\sum w_{xy}$ over the pairs $\{x,y\}\in\mathcal P_j$ with $x$ in one class and $y$ in the other. Multiply the lengths of $G_j$ by $n^{2-j}$, so that they lie in $[1,n^3]$. Proposition~\ref{prop:bounded} with $\Delta=n^3$ returns a cut measure on the classes. Replacing each set of this cut measure by the union of the classes in it and multiplying the weights by $n^{j-2}$ gives a cut measure $\mu_j$ on $V$ with
\[
  d_{\mu_j}\le d_j\qquad\text{and}\qquad\sum_{\{x,y\}\in\mathcal P_j}w_{xy}\,d_{\mu_j}(x,y)\ \ge\ \gamma_0\sum_{\{x,y\}\in\mathcal P_j}w_{xy}\,d_j(x,y).
\]

For an edge $uv$ of length $\ell>0$, let $n^i\le\ell<n^{i+1}$. In the group $j$, the new length of this edge is at most $n^{j+1}$, at most $\ell$, and zero when $j\ge i+3$. Since $d_{\mu_j}(u,v)\le d_j(u,v)$, which is at most the new length of the edge,
\[
  \sum_j d_{\mu_j}(u,v)\ \le\ \sum_{j<i}n^{j+1}+3\ell\ \le\ \Bigl(\frac{n}{n-1}+3\Bigr)\ell\ \le\ 5\ell,
\]
and edges of length zero have $d_{\mu_j}(u,v)=0$. Hence the output $\mu=\frac15\sum_j\mu_j$ satisfies $d_\mu\le d$ on every edge, and therefore everywhere. For the lower bound, the groups are disjoint and $d_\mu\ge\frac15d_{\mu_j}$ for every $j$, so the second relation for $\mu_j$ and \eqref{eq:dj-lower} give
\[
\begin{aligned}
  \sum_{\{x,y\}}w_{xy}\,d_\mu(x,y)\ &\ge\ \frac15\sum_j\sum_{\{x,y\}\in\mathcal P_j}w_{xy}\,d_{\mu_j}(x,y)\ \ge\ \frac{\gamma_0}5\sum_j\sum_{\{x,y\}\in\mathcal P_j}w_{xy}\,d_j(x,y)\\
  &\ge\ \frac{\gamma_0}{10}\sum_{\{x,y\}}w_{xy}\,d(x,y).
\end{aligned}
\]
There is one call of Proposition~\ref{prop:bounded} for each nonempty group, with $\Delta=n^3$ and input of polynomial size, so the algorithm runs in polynomial time. This proves Proposition~\ref{prop:core} with $\gamma=\gamma_0/10$.
\end{proof}

\section{The Multiscale Construction}\label{sec:construction}

Proposition~\ref{prop:bounded} is proved by computing one run of the random construction of~\cite{Ope26} and fixing its random choices deterministically. The construction builds a cut measure by random local changes, one distance scale at a time, from the coarsest scale to the finest. Apart from the three changes of Section~\ref{sec:changes}, everything in this section is taken from~\cite{Ope26}. Throughout Sections~\ref{sec:construction} to~\ref{sec:choosing}, $G=(V,E)$ is connected and planar with $n\ge2$ vertices and edge lengths in $[1,\Delta]$, and $d=d_G$. Deleting loops and keeping a shortest edge of each class of parallel edges does not change $d$, so we assume that~$G$~is~simple.

The construction takes place on a space of vertical lines that realizes the metric of $G$. Fix a root $o$, a shortest-path tree, and the heights $h=d(o,\cdot)$. Replace each edge $uv$ outside the tree by two branches rising from $u$ and from $v$, of lengths $\frac12(\ell(uv)+h(v)-h(u))$ and $\frac12(\ell(uv)+h(u)-h(v))$, so that their tops lie at the same height. In the tree enlarged by these branches, every path from $o$ to a leaf, extended by separate rays below $o$ and above the leaf, becomes a vertical \emph{column}, a copy of the real line parametrized by height (Figure~\ref{fig:columns}). The columns are arranged in a circle, in the order in which their leaves appear around the tree in a plane drawing of $G$. Two columns that are neighbors in this order are glued at the heights of their common part. Two columns whose leaves are the two branch tops of one edge are glued at the height of these tops, and the glued point is their \emph{tip}. The gluings between different pairs of columns do not cross. This is where planarity is used~\cite[Definition~2.1 and proof of Proposition~2.3]{Ope26}.

Identifying glued points gives a space $X$, in which the length of a path is its total vertical movement. It contains every vertex as a point and realizes $d$ on $V$~\cite[Proposition~2.3]{Ope26}, and we also write $d$ for its distance and $B(v,\rho)$ for its closed balls. It has at most $n+2|E|\le7n$ columns, and a combinatorial plane embedding, which gives the circular order of the leaves, is found in linear time~\cite{HT74}, \cite[Theorem~1]{MM96}. If there is only one column, then $|h(x)-h(y)|=d(x,y)$ for all vertices, the cuts by height, weighted by the gaps between consecutive vertex heights, realize $d$ exactly, and Proposition~\ref{prop:bounded} holds. We assume from now on that there are at least two columns.

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=butt,line join=round,
  column/.style={line width=2.4pt},
  point/.style={draw=linkblue!85!black,fill=white,line width=.75pt,rounded corners=2pt},
  lab/.style={font=\small,inner sep=2pt}]
  \colorlet{figblue}{linkblue!78!white}
  \draw[column,figblue!46] (-0.280,-0.720) .. controls (-0.214,-0.504) and (-0.062,-0.338) .. (-0.062,0.000) -- (-0.062,0.620) .. controls (-0.062,0.781) and (-0.128,0.902) .. (-0.224,0.985) .. controls (-0.320,1.068) and (-0.444,1.118) .. (-0.569,1.166) .. controls (-0.695,1.213) and (-0.825,1.258) .. (-0.936,1.320) .. controls (-1.046,1.382) and (-1.137,1.460) .. (-1.194,1.577) .. controls (-1.467,2.138) and (-0.950,2.301) .. (-0.950,2.800) -- (-0.950,3.420);
  \draw[column,figblue!46] (0.840,-0.720) .. controls (0.613,-0.537) and (0.188,-0.437) .. (0.188,0.000) -- (0.188,0.620) .. controls (0.188,0.769) and (0.244,0.860) .. (0.340,0.937) .. controls (0.435,1.014) and (0.572,1.072) .. (0.717,1.131) .. controls (0.863,1.189) and (1.017,1.248) .. (1.146,1.339) .. controls (1.275,1.430) and (1.380,1.558) .. (1.412,1.739) .. controls (1.533,2.426) and (2.500,2.403) .. (2.500,3.100) -- (2.500,3.720);
  \fill[white,path fading=south] (-1.10,2.94) rectangle (-0.80,3.46);
  \fill[white,path fading=south] (-1.10,2.94) rectangle (-0.80,3.46);
  \fill[white,path fading=south] (2.35,3.24) rectangle (2.65,3.76);
  \fill[white,path fading=south] (2.35,3.24) rectangle (2.65,3.76);
  \draw[column,figblue] (-0.840,-0.720) .. controls (-0.613,-0.537) and (-0.188,-0.437) .. (-0.188,0.000) -- (-0.188,0.620) .. controls (-0.188,0.750) and (-0.231,0.826) .. (-0.306,0.890) .. controls (-0.380,0.955) and (-0.490,1.002) .. (-0.614,1.049) .. controls (-0.737,1.095) and (-0.873,1.141) .. (-0.997,1.211) .. controls (-1.121,1.281) and (-1.235,1.378) .. (-1.306,1.523) .. controls (-1.582,2.087) and (-2.466,2.025) .. (-2.400,2.650) .. controls (-2.287,3.724) and (-0.263,3.112) .. (-0.263,4.300) .. controls (-0.263,4.592) and (-0.503,4.757) .. (-0.650,4.920);
  \draw[column,figblue] (0.280,-0.720) .. controls (0.214,-0.504) and (0.062,-0.338) .. (0.062,0.000) -- (0.062,0.620) .. controls (0.062,0.804) and (0.144,0.940) .. (0.261,1.034) .. controls (0.377,1.128) and (0.525,1.188) .. (0.671,1.247) .. controls (0.817,1.306) and (0.962,1.363) .. (1.074,1.441) .. controls (1.185,1.520) and (1.263,1.614) .. (1.288,1.761) .. controls (1.501,2.965) and (-0.138,3.019) .. (-0.138,4.300) .. controls (-0.138,4.592) and (0.103,4.757) .. (0.250,4.920);
  \fill[white,path fading=south] (-0.80,4.44) rectangle (0.40,4.96);
  \fill[white,path fading=south] (-0.80,4.44) rectangle (0.40,4.96);
  \fill[white,path fading=north] (-0.94,-0.75) rectangle (0.94,-0.20);
  \fill[white,path fading=north] (-0.94,-0.75) rectangle (0.94,-0.20);
  \draw[point] (-0.260,-0.072) rectangle (0.260,0.072);
  \draw[point] (-0.260,0.548) rectangle (0.260,0.692);
  \draw[point,rotate around={26:(-1.25,1.55)}] (-1.385,1.478) rectangle (-1.115,1.622);
  \draw[point,rotate around={-10:(1.35,1.75)}] (1.216,1.678) rectangle (1.485,1.822);
  \draw[point,rotate around={-6:(-2.40,2.65)}] (-2.472,2.578) rectangle (-2.328,2.722);
  \draw[point] (-1.022,2.728) rectangle (-0.878,2.872);
  \draw[point] (2.428,3.028) rectangle (2.572,3.172);
  \draw[point,fill=linkblue!85!black] (-0.335,4.228) rectangle (-0.066,4.372);
  \node[lab,right=9pt] at (0.00,0.00) {$o$};
  \node[lab,left=3pt] at (-2.40,2.65) {$u$};
  \node[lab,right=5pt] at (1.35,1.75) {$v$};
  \node[lab,right=6pt] at (-0.20,4.30) {tip};
  \node[lab,below] at (-0.840,-0.72) {$1$};
  \node[lab,below] at (-0.280,-0.72) {$2$};
  \node[lab,below] at (0.280,-0.72) {$3$};
  \node[lab,below] at (0.840,-0.72) {$4$};
\end{tikzpicture}
\caption{Four columns and their gluings, with height increasing upward. Columns run side by side where they are glued. The white marks are vertices. An edge $uv$ outside the tree is replaced by the branches of columns $1$ and $3$ above $u$ and $v$, and these columns meet again only at their tip.}\label{fig:columns}
\end{figure}

The construction assigns to every point $v\in X$ two measurable subsets $\mathcal A_v$ and $\mathcal B_v$ of a label space $\Omega$ with a measure $|\cdot|$. A label $\omega$ gives the cut $\{v\in V:\omega\in\mathcal A_v\}$, and $v$ is \emph{active} for $\omega$ if $\omega\in\mathcal A_v$. The two families are called system~$A$ and system~$B$. System~$B$ serves the pairs that system~$A$ does not separate. For a fixed label, the active points of each column form an upper interval, and the labels whose activity changes along a vertical interval have measure equal to its length~\cite[Section~3.2]{Ope26}. Following a shortest path therefore gives $|\mathcal A_x\triangle\mathcal A_y|\le d(x,y)$, and likewise in system~$B$. The cut measure of a run, read off in Section~\ref{sec:computing}, gives each system half the weight, so this is the upper bound $d_\mu\le d$ of Proposition~\ref{prop:bounded}, and it holds for every run.

The sets are described locally. A \emph{chart} consists of a region $\mathcal R\subseteq X$, a \emph{field} $P$, which is a real function defined at least on $\mathcal R$, and two functions $Z$ and $\sigma$ on $\Omega$ whose joint law is Lebesgue measure times a fair sign. The chart defines, for $v\in\mathcal R$~\cite[(4)]{Ope26},
\[
  \mathcal A_v=\{\omega\in\Omega:Z(\omega)<h(v)+\sigma(\omega)\,\kappa P(v)\},
\]
where $\kappa$ is a small constant, $\kappa_A$ or $\kappa_B$ according to the system. The regions of the charts of one system partition $X$. Averaging over the two signs gives, for two points $x,y$ of one region~\cite[(5)]{Ope26},
\begin{equation}\label{eq:chart-distance}
  |\mathcal A_x\triangle\mathcal A_y|=\max\{|h(x)-h(y)|,\ \kappa|P(x)-P(y)|\}.
\end{equation}
Two points of one region whose heights and fields are nearly equal are therefore separated by raising the field near one of them by a fixed amount and not~near~the~other.

The steps of a run are indexed by dyadic scales. At the step of scale $r$ we measure lengths in units of $r$, and the step handles the pairs with $r\le d(x,y)<2r$. Such a pair is \emph{eligible} if $B(x,5r)\cup B(y,5r)$ lies in one region of each system~\cite[Section~3.3]{Ope26}. Then $x$ and $y$ share a chart in each system and \eqref{eq:chart-distance} applies to them. If their heights, or their fields in one system, already differ by fixed amounts~\cite[(19)]{Ope26}, they are separated by \eqref{eq:chart-distance} and the step may leave them alone. Otherwise the construction can separate them in one of four ways. Which way serves a pair, if any, is decided by the past and by the bands and cells of the step, described next. The step itself applies one way, chosen at random, to all its pairs.

Changes are made inside parts of $X$ of bounded height. A step cuts the height axis into \emph{broad bands} of width $a_1$, with a random shift, and independently into \emph{narrow bands} of width $a_2\le a_1$. For a band $I$, the part of $X$ at heights in $I$ falls into connected components, and $d_I$ denotes the distance along paths inside this part. In each component of a broad band, a column is placed in a layer according to the $d_I$-distance from a fixed base point to its point at the middle height of the band. The layers have equal width and start at a random origin, and each layer is split into its connected components, the \emph{cells}. Cells have diameter much smaller than $r$, so the two endpoints of a pair lie in different cells.

A vertex is \emph{interior} if its narrow band lies in its broad band, its height avoids the outer tenths of both bands, and every column through it is far from the thresholds between layers, in this division into cells and in a finer one introduced later. If the heights of a pair differ by less than the fixed amount above, both endpoints are interior in the same bands with probability at least $1/4$~\cite[Section~5.2]{Ope26}.

The first way is the \emph{main update}, which changes only system~$A$. In system~$A$ the field of every chart has the form $c\pm s$ with a constant $c$ and a function $s$ of the chart, which is zero at the start. The update raises $s$. Each cell has a fair coin, which keeps or suppresses it, and a cell is \emph{available} if the ball of radius $1$ around it lies in one region of system~$A$. In every available cell that is kept, $s$ is replaced by the larger of $s$ and the proposal $\min\{\tilde s,s_h\}$~\cite[(24)]{Ope26}.

The function $\tilde s$ is built by an \emph{interpolation}~\cite[Theorem~4.1]{Ope26}, which on a component of a band approximates a function of Lipschitz constant below one by nested minima and maxima of \emph{formulas}, each a constant plus or minus the $d_I$-distance to a point. Here it approximates from below the target of the update~\cite[(21)]{Ope26}. The target is the largest function with Lipschitz constant slightly less than one that is at most a constant everywhere and at most $s$ on those columns of the cell that are glued, inside the band, to columns outside the cell. The \emph{height branch} $s_h$, a function of the height alone, stays below $s$ near the two ends of the broad band. The new field therefore agrees with the old one on the boundary of the cell and near the ends of the band, which is what gluing it to the old charts requires~\cite[Lemma~6.1]{Ope26}.

In this update and in the secondary update below, the raised function takes at every point the value of one of several candidates: its old value, a formula of an interpolation with the shift and sign that it has in the proposal, or another branch of the proposal. We say that the candidate whose value is taken, with ties broken by a fixed rule, \emph{wins} there. The winning candidate determines the chart at that point: the old chart where the old value wins, and otherwise a new chart of one of three shapes. A winning formula gives an \emph{ordinary chart}, whose field is a constant plus or minus the $d_I$-distance to a point. Where a height branch wins, the new field is a function $\psi$ of the height alone. With the increasing bijection $\phi_\sigma(H)=H+\sigma\kappa\psi(H)$ of~\cite[Lemma~3.1]{Ope26}, the condition $\omega\in\mathcal A_v$, that is $Z<\phi_\sigma(h(v))$, becomes $\phi_\sigma^{-1}(Z)<h(v)$, so the new chart is recorded with field zero and with $\phi_\sigma^{-1}(Z)$ in place of $Z$. It also receives a new sign that is independent of $\phi_\sigma^{-1}(Z)$, since the old sign~$\sigma$ is not. Such a chart is called \emph{rebased}. The third shape, an ordered chart, arises only in the secondary update and is described there. Every new chart is created inside one old region~\cite[Section~3.1]{Ope26}, so the regions are only refined as a run proceeds.

To see which pairs the main update separates, let both endpoints of an eligible pair be interior in the same bands. Their cells are then available. At an endpoint $w$, the proposal exceeds $s(w)$ by a fixed amount unless $s$ decreases from $w$, along a shortest path of small length inside the broad band, at almost the largest rate that its Lipschitz bound allows. Precisely, the exception is that some point $z$ with $10^{-5}\le d_I(w,z)\le0.02$ satisfies $s(z)\le s(w)-d_I(w,z)+\epsilon$, where $I$ is the broad band and $\epsilon$ is a fixed tolerance far smaller than $10^{-5}$~\cite[Section~5.1]{Ope26}. A shortest path to such a point is called a \emph{descending path}~\cite[Definition~6.2, Lemma~6.3]{Ope26}. If some endpoint has no descending path, then keeping its cell and suppressing the cell of the other endpoint separates the pair~\cite[Corollary~6.4]{Ope26}.

The second way, for pairs whose endpoints both have descending paths, needs no change. The cut measure of a run uses the following refinement of system~$A$, in which a tip may already separate such a pair. For a label $\omega$, join two columns if they share a point that is active for $\omega$, and split the active vertices into the components of the resulting graph on columns. This refinement still satisfies the upper bound~$d$~\mbox{\cite[Lemma~3.2]{Ope26}}.

Consider a tip whose gluing has a column through $x$ and a column through $y$ strictly on its two sides in the circular order. We call it a \emph{separating tip} of the pair if it is close to an endpoint, lies at a height in the narrow band of the pair, and has a clearly smaller value of $s$ than one endpoint, with the exact constants of~\cite[Lemma~6.5]{Ope26}. For a separating tip, $x$ and $y$ are active and the tip is inactive for a set of labels of positive measure~\cite[Lemma~6.5]{Ope26}, and for these labels the refinement puts $x$ and $y$ into different components. Indeed, the two columns glued at the tip share no point above it with any other column, so all their shared points are inactive when the tip is. Two columns that share a point are linked through gluings at that point, and since gluings do not cross, every chain of gluings from the side of $x$ to the side of $y$ passes through one of the two columns. So no such chain is active~\cite[Lemma~3.2]{Ope26}, and a pair with a separating tip is already separated.

The pairs that remain have both endpoints interior in the same bands, descending paths at both ends and no separating tip. Their endpoints are called \emph{seeds}. Seeds are put into \emph{groups} according to their bands, their old charts, and a second, finer division of the broad bands into cells with its own random origin~\cite[Section~6.2]{Ope26}. The descending paths and the absence of separating tips keep the seeds sparse. Every ball of $d_I$-radius $4R$ in a narrow band meets seeds of at most $M_{\mathrm{pack}}$ groups~\cite[Proposition~6.6]{Ope26}, where $R$ is a small constant of~\cite{Ope26}. As a result, with constant probability one group is kept while the groups near it are suppressed, and only boundedly many formulas can win near any point.

The third way is the \emph{secondary update}, which separates seeds in system~$B$. At first the charts of system~$B$ are of the same kind as those of system~$A$, with fields of the form $c\pm s$, and the update raises $s$. Each group has a fair coin, and in such a chart a kept group replaces $s$ near its seeds by the larger of $s$ and a proposal, the minimum of three branches: one interpolated from the distance to these seeds, one built from an ordered field, and a height branch~\cite[Section~8.1]{Ope26}. A field on a band is \emph{ordered} if it is Lipschitz on every column and there are two columns, its \emph{boundary columns}, such that at every height it does not decrease along either of the two arcs that lead from the first to the second in the circle of columns~\cite[Definition~7.1]{Ope26}. For two points $w,w'$ of one component of the band, some ordered field equals $d_I(w,\cdot)$ at $w'$ and is at most $d_I(w,\cdot)$ everywhere~\cite[Lemma~7.2]{Ope26}. Where the branch built from such a field wins, the update creates an \emph{ordered chart}, whose field is an ordered part, defined on the whole band of the old chart, plus $\lambda$ times the sum of the increments that the fourth way below adds to the chart at later steps, where $\lambda$ is a small constant of~\mbox{\cite[Section~5.1]{Ope26}}.

In a chart that is already ordered, one fair sign per chart, chosen at the step, decides whether the update raises the field or its negative. We call these two cases the \emph{orientations} of the chart, and in them the proposal has no branch built from an ordered field. A kept group uses only its \emph{admitted} seeds and acts only within $d_I$-distance $R$ of them, with $I$ the narrow band. At distance $R$, where the group stops acting, its proposal has to lie below the function that is being raised, since the new field could otherwise jump there. In a chart that is not ordered, the branch built from an ordered field ensures this wherever the branch interpolated from the distance does not, and all seeds are admitted. In an ordered chart a seed is admitted in an orientation if, at the points at $d_I$-distance $R$ from it, the function that is being raised is not much lower than at a representative of its group~\cite[Section~8.1 and~(37)]{Ope26}. When an endpoint of a pair is admitted, either the pair is already separated in system~$B$ or keeping its group and suppressing the other groups near either endpoint separates it~\cite[Lemma~8.2]{Ope26}.

The fourth way, the \emph{increment}, is for pairs with neither endpoint admitted in either orientation. Then the old chart of system~$B$ is ordered, and at each endpoint there are short paths along which its ordered part rises and falls. The \emph{transverse field} $t$ of the chart~\cite[Definition~7.3]{Ope26} is nonnegative on one of the two arcs between the boundary columns of the chart, the \emph{positive arc} of the chart, and nonpositive on the other. For these pairs it takes values of opposite signs at $x$ and $y$, so exactly one endpoint lies on the positive arc~\cite[Lemma~7.6]{Ope26}. The increment of~\cite{Ope26} adds to every ordered chart a truncated multiple of $t$ with one fair sign per chart, and for the favorable sign it separates $x$ and $y$~\cite[Lemma~8.4]{Ope26}.

Every formula of an interpolation has a random \emph{noise} of its own, so that two candidates rarely take close values at a given point and a small ball around it is rarely split. The height branches and the branches built from ordered fields have noises of their own as well, called \emph{offsets}. The formulas are built on a tree. In a component of a band, take for each integer $j\ge0$ the columns whose point at the middle height of the band lies at $d_I$-distance at least $j$ times a fixed width from a base point. Their connected components, with columns connected through their gluings inside the band, are the nodes at level $j$, and the node at level $0$ is the root. The parent of a node at a positive level is the node of the previous level that contains it, and the node of a column is the deepest node that contains it. The function built at a node only has to agree with its parent's near the columns through which the node is entered from outside~\cite[Section~4.1]{Ope26}. Only boundedly many formulas can win on a small ball, and the list of them is determined before the noises are drawn~\cite[Lemmas~4.3 and~4.4]{Ope26}. Apart from its own noise, which enters additively, a formula depends only on the noises of formulas at shallower levels of the interpolation~\cite[Section~4.2]{Ope26}.

The way a step applies is its \emph{mode}: main update, no change, secondary update or increment, each with probability $1/4$~\cite[Section~5.2]{Ope26}. In all, a step chooses the two shifts of the bands, the origins of the cells, the mode, the signs of the ordered charts, the coins, and finally the offsets and the noises, each uniformly and independently of the earlier choices. The shifts and origins take $1/\eta$ equally spaced values in their periods. The offsets and noises are drawn from intervals, and they take the points that divide these intervals into $1/\eta$ equal parts, which~\cite[Section~5.2]{Ope26} allows. We take $\eta$ to be the largest power of two that is smaller than the ratio of the smallest scale used to the largest and so small that the bound $1/4$ for interior endpoints still holds for these discrete shifts and origins. Then $1/\eta$ is bounded by a polynomial in $n\Delta$.

The steps use the dyadic scales $r$ such that some vertex distance lies in $[r,2r)$. For a large integer $m$, the scales whose exponents lie in one residue class modulo $m$ form a \emph{schedule}, processed from the coarsest scale to the finest, so that consecutive scales of a schedule differ by a factor at least $Q=2^m$. As in~\cite[Section~5.1]{Ope26}, $Q$ is chosen last, and its conditions are collected in Section~\ref{sec:choosing}. A schedule has $L$ steps, and the \emph{own scale} $r_{xy}$ of a pair is the scale $r$ of its schedule with $r\le d(x,y)<2r$.

\begin{proposition}[{\cite[Propositions~9.1 and~9.2]{Ope26}}]\label{prop:ope}
There are constants $M$, $b$, $p$, $\rho_0>0$ and $C_0$ such that the following hold at every step, of scale $r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At every point of $X$ and in either system, the label sets before and after the step differ in a set of measure at most $Mr$.
\item For every past in which a pair $\{x,y\}$ with $r\le d(x,y)<2r$ is eligible, with probability at least $p$ the step separates the pair in one of two senses. \textup{(a)} $|\mathcal A_x\triangle\mathcal A_y|\ge br$ or $|\mathcal B_x\triangle\mathcal B_y|\ge br$. \textup{(b)} There are a tip whose gluing has a column through $x$ and a column through $y$ strictly on its two sides, and a set of labels of measure at least $br$ in system~$A$ for which $x$ and $y$ are active and this tip is inactive.
\item For every past and every ball $B(v,\rho r)$ with $0<\rho\le\rho_0$ that lies in one region of each system, the probability that the step splits the ball between different regions is at most $C_0(\rho+\eta)$.
\end{enumerate}
\end{proposition}

For $Q$ large, the ball $B(x,20r_{xy})$ around an endpoint $x$ of a pair remains in one region of each system through the coarser steps of its schedule with probability at least $1/2$, and then the pair is eligible at its own step. The finer steps move the label sets by at most a small fraction of $br_{xy}$~\cite[Section~9.3]{Ope26}. For every pair, a run of its schedule therefore separates the pair by a constant fraction of its distance with constant probability, which gives the average lower bound that Proposition~\ref{prop:bounded} asks for.

\subsection{Three Changes}\label{sec:changes}

To compute a run exactly and to choose it deterministically, we change the construction of~\cite{Ope26} in three places.

The increment of~\cite[(41)]{Ope26} is not piecewise linear, and it depends on the region of the chart at its step, which the algorithm would have to store for every past step. We replace it by a bump at one endpoint of each pair that needs it. At a step of scale $r$ in increment mode, consider an ordered chart of system~$B$ and the pairs in it that the fourth way serves, and let $S$ be the set of their endpoints on the positive arc of the chart. The chart receives the increment
\begin{equation}\label{eq:increment}
  u_r(v)=\max\{0,\ E_Br-d(v,S)\},
\end{equation}
where $E_B=10^{-3}R$ is a constant of~\cite[Section~5.1]{Ope26}, and $u_r=0$ if $S$ is empty. Like the admission tests, $S$ is determined by the past and by the shifts and origins of the step~\cite[Section~5.2]{Ope26}.

\begin{lemma}\label{lem:increment}
Let $\mathcal R$ be the region of the chart at this step.
\textup{(i)} The function \eqref{eq:increment} is $1$-Lipschitz for $d$, vanishes at every point within distance $4r$ of $X\setminus\mathcal R$, and satisfies $0.006Rr<t<9r$ wherever it is positive.
\textup{(ii)} The sum of all increments of one ordered chart is $1$-Lipschitz for $d_I$, with $I$ the band of the chart. The increments keep the label sets of system~$B$ nested along every column, create no new chart boundaries, and move the label set of every point by measure at most $\kappa_B\lambda E_Br$.
\textup{(iii)} Let $\{x,y\}$ be one of these pairs, with $x\in S$, and let $P$ be the field of the chart. If $|P(x)-P(y)|<\lambda E_Br/2$ before the increment, then $|P(x)-P(y)|\ge\lambda E_Br/2$ after it.
\end{lemma}

\begin{proof}
We prove (i) and (ii) together by induction over the steps. For (i), the increment is $1$-Lipschitz because $d(\cdot,S)$ is. Every $w\in S$ is an endpoint of an eligible pair, so $B(w,5r)$ lies in $\mathcal R$ and in the band $I$~\cite[proof of Lemma~8.4]{Ope26}. If the increment is positive at $v$, then $d(v,w)<E_Br$ for some $w\in S$, so $d(v,X\setminus\mathcal R)>5r-E_Br>4r$. A shortest path from $w$ to $v$ lies in $B(w,5r)$, hence inside the band, so $d_I(v,w)<E_Br$. Since $t$ is $4$-Lipschitz for $d_I$~\cite[Lemma~7.4]{Ope26}, $|t(v)-t(w)|<4E_Br=0.004Rr$. As $w$ lies on the positive arc, $0.01Rr\le t(w)\le8r$ by~\cite[Lemma~7.6]{Ope26}. Its hypotheses hold by the proof of~\cite[Lemma~8.4]{Ope26}, which needs of the earlier increments only that their sum is Lipschitz for $d_I$ with constant at most $100$, and this holds by~(ii) at the earlier steps. This gives~(i).

For (ii), a chart receives at most one increment per step, and two of them, at scales $r'<r$, satisfy $r'\le r/Q$, so $9r'<0.0045Rr$ by $Q>2000/R$ in \eqref{eq:Q}. The transverse field of a chart does not change~\cite[Section~7.4]{Ope26}, so by~(i) the two increments have disjoint supports. Their sum is therefore at every point the largest of them, and it is $1$-Lipschitz for $d$, hence for $d_I\ge d$. The last paragraph of the proof of~\cite[Lemma~8.3]{Ope26} uses of the increments only that they vanish at the boundary of the region, that their sum is Lipschitz for $d_I$ with constant at most $100$, and that each is at most a constant times the scale. With the bound $E_Br$, it gives the other assertions of~(ii): the field has Lipschitz constant at most $4+\lambda<1/\kappa_B$ on every column, which keeps the sets nested, and it changes by at most $\lambda E_Br$, which moves the sets by measure at most $\kappa_B\lambda E_Br$.

For (iii), $t(y)<0$ by~\cite[Lemma~7.6]{Ope26}, so the increment vanishes at $y$ by~(i), while it equals $E_Br$ at $x$. So $P(x)-P(y)$ increases by $\lambda E_Br$.
\end{proof}

A pair served by the fourth way is therefore separated in one of two modes, no change or the increment, according to its past. If $|P(x)-P(y)|\ge\lambda E_Br/2$, no change keeps the separation of at least $\kappa_B\lambda E_Br/2$ given by \eqref{eq:chart-distance}, and otherwise the increment produces it, by Lemma~\ref{lem:increment}(iii). This alternative is all that the proof of~\cite[Proposition~9.1(ii)]{Ope26} needs in place of~\cite[Lemma~8.4]{Ope26}. Elsewhere the increment of~\cite{Ope26} enters only through the conclusions of~\cite[Lemma~8.3]{Ope26}, which Lemma~\ref{lem:increment}(ii) gives, so Proposition~\ref{prop:ope} holds after the change, with $b$ at most $\kappa_B\lambda E_B/2$.

In~\cite[Lemma~3.1]{Ope26}, the sign $\sigma$ of each rebased chart is a coordinate of the labels that no earlier chart uses. A schedule may create polynomially many rebased charts, and then the labels have exponentially many sign vectors. Instead we give each system the label space
\[
  \Omega=\mathbb R\times\{-1,1\}^{L+1}\quad\text{with coordinates }(z,\xi_0,\dots,\xi_L),
\]
with Lebesgue measure times the uniform measure. The initial chart has $Z=z$ and $\sigma=\xi_0$, and every chart rebased at step $k$ receives $\sigma=\xi_k$.

\begin{lemma}\label{lem:signs}
In every run, the functions $Z$ and $\sigma$ of every chart have joint law Lebesgue measure times a fair sign, and for a chart created at step $k$ or earlier they depend only on $z,\xi_0,\dots,\xi_k$.
\end{lemma}

\begin{proof}
We use induction over the steps. A chart given by a formula or by an ordered branch keeps the functions of its old chart. A chart rebased at step $k$ has $Z'=\phi_\sigma^{-1}(Z)$, where $Z$ and $\sigma$ belong to its old chart, created before step $k$, and $\phi_{\pm}$ are the increasing bijections of~\cite[Lemma~3.1]{Ope26}. The computation in the proof of~\cite[Lemma~3.1]{Ope26} shows that $Z'$ has Lebesgue law. Since $Z'$ is a function of $z,\xi_0,\dots,\xi_{k-1}$, it is independent of $\xi_k$, and $(Z',\xi_k)$ has the asserted law.
\end{proof}

The statements of~\cite{Ope26} about the label sets remain true with these signs, because they hold label by label or use only the joint law of $Z$ and $\sigma$ in one chart. Equation \eqref{eq:chart-distance} concerns two points of one chart, and in~\cite[Lemma~6.5]{Ope26} the endpoints and the tip lie in one chart. The argument of~\cite[Section~3.2]{Ope26} shows label by label that the sets are nested along every column and agree at gluings, and it uses~\cite[Lemma~3.1]{Ope26} in each chart to show that along a vertical interval they change by a set of measure equal to its length. The refinement of~\cite[Lemma~3.2]{Ope26} holds label by label. Lemma~\ref{lem:signs} preserves the joint law in every chart, and rebasing leaves unchanged, for every label, the set of points active for it, whichever sign the new chart receives~\cite[Lemma~3.1]{Ope26}.

Finally,~\cite[Section~5.2]{Ope26} forms the two divisions into cells of every component of a broad band with independently shifted origins. We use one origin for all components processed at a step, for each of the two divisions. Then a sufficient condition for a pair to be separated at its own step involves only boundedly many choices (Section~\ref{sec:choosing}). The construction uses the law of the origins only in the estimate that a pair is interior with probability at least $1/4$, and that estimate adds the failure probabilities at the two endpoints, each of which uses only the uniform law of the origin of one component. Proposition~\ref{prop:ope} and the other statements of~\cite{Ope26} that we use therefore hold for the modified construction, and from now on a run means a run of the~modified~construction.

\section{Computing a Run}\label{sec:computing}

The algorithm behind Proposition~\ref{prop:bounded} follows a run step by step, so a run needs a finite description that the algorithm can update. Every step refines the regions, and a direct estimate only shows that it multiplies the number of their pieces by at most a polynomial factor, which over the $L\le\log_2(n\Delta)+1$ steps of a schedule gives no polynomial bound. In fact the growth is only additive, because new charts are created only on sets inside single old regions, where the old field is the field of one chart and has a number of linear pieces bounded independently of the history (Lemma~\ref{lem:additive}).

Fields are built from distances, and a distance varies along a column in a simple way. Two columns share the common part of their tree paths, which ends at the height of a vertex, and possibly a tip. Cutting every column at the heights of all vertices and all tips therefore divides $X$ into \emph{segments}, open vertical intervals, possibly unbounded, such that every column either contains the whole segment or misses it. A path that starts inside a segment leaves it only through its ends. Consequently, for every closed interval $J$ inside a segment, with ends at heights $H_1<H_2$, and every set $Y\subseteq X$ disjoint from $J$,
\begin{equation}\label{eq:arc}
  d(H,Y)=\min\{d(H_1,Y)+H-H_1,\ d(H_2,Y)+H_2-H\}\qquad(H\in J),
\end{equation}
where a point of $J$ is written by its height. The same holds for $d_I$ when $J$ lies in the band $I$. Thus distances to a set are, on such intervals, minima of two affine functions of~the~height.

\begin{lemma}\label{lem:additive}
\textup{(i)} Every set on which an update acts, namely an available cell of the main update or the set of points within $d_I$-distance $R$ of the admitted seeds of a group of the secondary update, with $I$ the narrow band, lies in one region of its system before the step.
\textup{(ii)} At every time, for every chart and every interval inside its region and inside one segment, the field of the chart has a number of linear pieces on the interval bounded by a polynomial in $n$ and $\Delta$ alone.
\end{lemma}

\begin{proof}
Part (i) holds because a cell is available only if a ball around it lies in one region of system~$A$, and because the set on which a group acts lies in the old chart of its seeds, by the eligibility of the seeds~\cite[proof of Lemma~8.1]{Ope26}.

For (ii), the field of an ordinary chart is a constant plus or minus the distance to a point, so on every interval inside a segment it has at most two pieces, by \eqref{eq:arc} if the point lies outside the interval, and because the distance is a difference of heights if it lies inside. A rebased chart has field zero, and the initial charts have constant fields.

The field of an ordered chart is its ordered part plus $\lambda$ times the sum of its increments. On each column, the ordered part is an affine image of a lower envelope of at most $7n$ capped distance functions, or, in the exceptional cases of~\cite[Lemma~7.2]{Ope26}, of a capped function of the height or of zero. As for ordinary charts, it therefore has polynomially many pieces on every interval inside a segment. By Lemma~\ref{lem:increment}(ii), the sum of the increments \eqref{eq:increment} of the chart is at every point the largest of them, that is, the largest of $0$ and of the functions $E_Br'-d(\cdot,S)$ with $S$ nonempty. The sets $S$ consist of vertices, which lie outside the interval, so by \eqref{eq:arc} each of these functions is there the largest of two affine functions with slopes $-1$ and $1$. Among affine functions of the same slope one is the largest, so the sum of the increments is the largest of $0$ and two affine functions, with at most three pieces on the interval. The field therefore has polynomially many pieces there.
\end{proof}

Fix a schedule and values of all random choices. On every column a region is a finite union of intervals, whose ends we call the \emph{boundary points} of the regions. After $k$ steps, the run is given by the regions of both systems and by the following data for each chart.
\begin{itemize}
\item An ordinary chart stores its old chart, its band, its constant, its sign and the point from which its distance is measured.
\item A rebased chart stores its old chart, the function $\psi$ of the height that defines it, and the step of its sign.
\item An ordered chart stores its old chart, its band, its ordered part with its two boundary columns and its positive arc, fixed when the chart is created, and for each of its increments the scale and the set $S$.
\end{itemize}
A chart whose region becomes empty is kept, because Lemma~\ref{lem:measure} needs the rebasings in the history of every chart, which the chain of its old charts records.

\begin{lemma}\label{lem:run}
Fix a schedule and the values of the random choices of its first $k$ steps. \textup{(i)} Each of these steps creates a number of boundary points bounded by a polynomial in $n$ and $\Delta$ alone. \textup{(ii)} The run after $k$ steps can be computed in time polynomial in $n$, $\Delta$ and the input size.
\end{lemma}

\begin{proof}
A step processes only the bands that meet the interval $[\min_Vh-6,\max_Vh+6]$ of heights in units of the scale~\cite[Section~5.2]{Ope26}. From the run before it, a step computes these processed bands and their components, the cells of both divisions, the seeds with their groups and admitted seeds, the interpolations, and the new~regions~and~charts.

For (i), new charts are created only on the available cells that are kept and on the sets on which kept groups act, since the other modes keep the regions (Lemma~\ref{lem:increment}(ii)). There are polynomially many of these sets. Indeed, the heights of the vertices lie in $[0,n\Delta]$ in units of the scale, so there are polynomially many processed bands. Every column belongs to exactly one cell of each division of a processed broad band, so there are at most $7n$ cells in each division, and there are at most $n$ groups. In each component of a narrow band a group acts only on the points within $d_I$-distance $R$ of its admitted seeds~\cite[Lemma~8.1]{Ope26}, a union of polynomially many intervals by \eqref{eq:arc}. By Lemma~\ref{lem:additive}(i), each of these sets lies in one old region.

Subdivide every segment at the ends of these cells and sets. Outside their union no new boundary points arise. On each resulting interval inside one of these cells and sets, the raised function is obtained by maxima and minima from its old value, taken from one old chart, and from the branches of the proposals that act there, and the new chart at a point is determined by the winning branch and, for an interpolation, by the winning formula. The old value has polynomially many pieces there by Lemma~\ref{lem:additive}(ii). An interpolation output is, on such an interval, a nested minimum and maximum of formulas, at most six for each node on the path from the node of the column to the root~\cite[Section~4.2]{Ope26}. There are $O(n)$ such nodes, each formula has at most two pieces, and the other branches have polynomially many pieces. For ties,~\cite[Section~3.1]{Ope26} asks only for a fixed rule. We give priority to the old value and then to the branches in a fixed order, and inside an interpolation we use the rule of~\cite[Section~4.2]{Ope26}. Then the winner changes only at breakpoints of these functions and at crossings of two of their affine pieces. Every column meets $O(n)$ segments, so a step creates polynomially many boundary points. This proves (i).

For (ii), take a band $I$ and finitely many sources, each a point or a closed interval of a column. Divide the segments further at the ends of the sources and of the band. A shortest-path algorithm on the finite graph formed by the resulting intervals inside the band, started from their ends in the sources, gives the distances at all their ends, and \eqref{eq:arc} gives them inside the intervals outside the sources. The processed bands and their components follow from these distances. The auxiliary points that~\cite[Sections~4.1, 5.2 and~6.1]{Ope26} fixes before sampling, such as base points, are chosen by a fixed rule, for instance by least column index, and then the cells of both divisions also follow~from~distances.

The seeds, their groups and the admitted seeds are decided by tests that involve distances and old fields at finitely many points and minima of an old field plus a multiple of a distance over finite unions of closed intervals. Admission compares with a representative of each group~\cite[Section~8.1]{Ope26}, which is chosen by the same fixed rule. By \eqref{eq:arc} and Lemma~\ref{lem:additive}(ii), each such minimum is attained at an end or a breakpoint of these intervals. The inputs of the interpolations are minima of the same kind~\cite[(21)]{Ope26}. A component of a band has diameter at most $7n$ times its width, because a shortest path inside the band uses each column at most once~\cite[Lemma~2.2]{Ope26}, so an interpolation tree has depth $O(n)$ and $O(n)$ nodes per level. The constant of each formula is, up to its noise, the value at one point of the input or of the function computed at the parent node, so the formulas are computed level by level. The new regions and charts then follow as in the count above. In increment mode, the same tests decide the set $S$ of every ordered chart, since its positive arc is a set of columns, and the increments follow from distances to $S$.

All numbers that occur are rational. In units of the scale, every affine piece has its slope in a fixed finite set: $0$ and $\pm1$ for distances, formulas and increments, and finitely many values for ordered parts, height branches and the changes of coordinates $\phi_\sigma$. Every new number arises from earlier ones by additions and by multiplications with numbers from a list that depends only on $n$ and $\Delta$: slopes, inverses of differences of two slopes, constants of~\cite{Ope26}, chosen rational as~\cite[Section~5.1]{Ope26} permits, the grid step, and the powers of two up to $n\Delta$ and their inverses. The numbers in this list have a common denominator with $O(\log(n\Delta))$ bits, and the number of operations is polynomial. Every denominator therefore divides a polynomial power of this common denominator times a common denominator of the input lengths.

The absolute values have polynomially many bits as well. Every number of the run arises from the input numbers by polynomially many additions, subtractions, maxima, minima and multiplications by numbers of the list above. Let $B\ge2$ bound the absolute values of the numbers in this list, so that $B$ has $O(\log(n\Delta))$ bits, and let $U\ge1$ bound the absolute values of the input numbers. Each operation at most doubles the largest absolute value so far or multiplies it by at most $B$, so after $a$ operations every absolute value is at most $U(2B)^a$. Hence all encoding lengths are polynomial, and every step takes time polynomial in $n$, $\Delta$ and the input size.
\end{proof}

The cut measure of a run is read off from the label sets. Once the signs $\xi_0,\dots,\xi_L$ are fixed, every vertex is active exactly below a single threshold of the real coordinate $z$, so the cuts change only at finitely many values of $z$.

\begin{lemma}\label{lem:measure}
For every run there is a cut measure $\mu$ on $V$, computable from the run in time polynomial in $n$, $\Delta$ and the input size, such that for all $x,y\in V$
\[
  d_\mu(x,y)=\frac12\int_\Omega\sum_K\bigl|1_{S_K(\omega)}(x)-1_{S_K(\omega)}(y)\bigr|\,d\omega+\frac12\int_\Omega\bigl|1_{S_B(\omega)}(x)-1_{S_B(\omega)}(y)\bigr|\,d\omega,
\]
where $S_B(\omega)=\{v\in V:\omega\in\mathcal B_v\}$ and, for each component $K$ of the refinement of system~$A$ for $\omega$, in which columns sharing a point active for $\omega$ are joined, $S_K(\omega)$ is the set of vertices active for $\omega$ in system~$A$ whose columns lie in $K$. Moreover $d_\mu\le d$ on $V$.
\end{lemma}

\begin{proof}
Fix $\xi\in\{-1,1\}^{L+1}$. By the proof of Lemma~\ref{lem:signs}, the function $z\mapsto Z(z,\xi)$ of a chart is a composition of at most $L$ increasing piecewise linear bijections $\phi_\sigma^{-1}$, one for each rebasing in its history. A point $v$ in the region of a chart is therefore active exactly when $z$ lies below a threshold $z_v(\xi)$, obtained from $h(v)+\sigma\kappa P(v)$, with the sign $\sigma$ of the chart, by applying in the reverse order the maps $\phi_\sigma$ of the rebasings in its history. This threshold is rational and computable when $v$ is a vertex or the highest point shared by two columns. The active points of a column form an upper interval of heights, so two columns are joined in the refinement exactly when the highest point they share is active. For fixed $\xi$, the sets $S_B$ and $S_K$ thus depend only on the position of $z$ among the thresholds of the vertices and of the highest shared points of pairs of columns.

The algorithm therefore sorts these thresholds and, for every two consecutive ones $z'<z''$, takes the sets $S_B$ and $S_K$ at a point of $(z',z'')$, each with weight $(z''-z')2^{-L-2}$, which is half the measure of $(z',z'')\times\{\xi\}$. Below all the thresholds every set equals $V$, because $X$ is connected, and above them all sets are empty, so neither range contributes to the integrals. Doing this for all $2^{L+1}\le4n\Delta$ sign vectors gives a cut measure $\mu$ of polynomial size that satisfies the formula of the lemma.

The first integral is the refined pseudometric of system~$A$ and the second the pseudometric of system~$B$, and both are at most $d$, by~\cite[Lemma~3.2]{Ope26} and by the upper bound in Section~\ref{sec:construction}. Hence $d_\mu\le d$.
\end{proof}

\section{Choosing a Run}\label{sec:choosing}

A random run satisfies Proposition~\ref{prop:bounded} on average. We fix its random choices one at a time by the method of conditional expectations with a pessimistic estimator $\Psi$~\cite{Rag88}. At its own step a pair succeeds if a few discrete choices take the values specified below, which guarantee its separation. The estimator counts a pair whose step is past by whether it succeeded, and a pair of the current step by its conditional probability of success, computed with Lemma~\ref{lem:success}. A pair whose step is still to come is counted by a lower bound on the probability that it will succeed. If its ball, of radius $20r_{xy}$ around one endpoint, stays in one region until its step, the pair succeeds there with probability at least $p$, so it is counted by $p(1-e)$, where $e$ is the sum of estimates, built from Lemma~\ref{lem:candidates}, of the probabilities that the steps before its own split its ball. If the ball is split before the step of the pair, the estimate for the splitting step has become at least one by the end of that step, so the pair can count zero from then on without lowering $\Psi$. Choosing every value so that $\Psi$ does not decrease then gives the proposition.

Let $W=\sum_{\{x,y\}}w_{xy}\,d(x,y)$, and assume $W>0$, since otherwise the empty cut measure works. For a schedule, let $W'$ be the part of $W$ contributed by the pairs whose own scale lies in it. Every pair at positive distance has its own scale in exactly one schedule, so some schedule has $W'\ge W/m$. Fix this schedule, let $r_1>\dots>r_L$ be its scales, let $k_{xy}$ be the step of the own scale of a pair, and order the vertices once and for all. Within a step, the choices are made in the order of Section~\ref{sec:construction}: the shifts, the origins, the mode, the signs, the coins, then the offsets, and finally the noises, one interpolation after another and, within an interpolation, from shallower to deeper levels.

The construction separates an eligible pair in one of the ways of Section~\ref{sec:construction}, and the past, the shifts and the origins decide which way applies. An eligible pair \emph{succeeds} at its step if the first applicable case below allows success and the mode, the sign and the coins of the step take the values that this case requires.
\begin{enumerate}[label=(\alph*)]
\item If the heights or fields of $x$ and $y$ already differ by at least the fixed amounts of Section~\ref{sec:construction}, the mode is no change.
\item Otherwise, if $x$ and $y$ are not both interior in the same bands, the pair does~not~\mbox{succeed}.
\item Otherwise, if an endpoint has no descending path, that is, no short path along which $s$ falls almost as fast as its Lipschitz bound allows, the mode is the main update, the cell of the first such endpoint is kept, and the cell of the other endpoint is suppressed.
\item Otherwise, if the pair has a separating tip, the mode is no change.
\item Otherwise $x$ and $y$ are seeds. If one of them is admitted in some orientation, take the first such endpoint and, if the old chart of system~$B$ is ordered, the first orientation in which it is admitted. If $|\mathcal B_x\triangle\mathcal B_y|$ is already at least $0.01\kappa_BR$ in units of the scale, the mode is no change~\cite[proof of Lemma~8.2]{Ope26}. Otherwise the mode is the secondary update, the sign of the chart, if it is ordered, selects this orientation, the group of this endpoint is kept, and all other groups with a seed within $d_I$-distance $R$ of $x$ or of $y$, with $I$ the narrow band, are suppressed.
\item If neither endpoint is admitted in either orientation, let $P$ be the field of the old chart of system~$B$. If $|P(x)-P(y)|\ge\lambda E_B/2$ in units of the scale, the mode is no change. Otherwise the mode is the increment.
\end{enumerate}
Coins that affect neither the run nor the success of any pair, such as those of cells that are not available, are skipped. Decreasing $p$ and $b$ keeps Proposition~\ref{prop:ope} true, so we may assume that $p\le2^{-2M_{\mathrm{pack}}-5}$ and that $b$ is at most each of the constant separations, in units of the scale, that these cases produce.

\begin{lemma}\label{lem:success}
Let $\{x,y\}$ be eligible at its step. \textup{(i)} Whether the pair can succeed, and which choices success requires, are determined by the past, the shifts and the origins and computable from them in time polynomial in $n$, $\Delta$ and the input size. Success requires one mode, at most one sign and at most $2M_{\mathrm{pack}}$ coins. \textup{(ii)} If the pair succeeds, then for all values of the other choices of the step it is separated in one of the two senses of Proposition~\ref{prop:ope}\textup{(ii)}. \textup{(iii)} The pair succeeds with probability at least $p$.
\end{lemma}

\begin{proof}
For (i), the tests in the cases use only the old fields and the bands and cells of the step, which are computed as in Lemma~\ref{lem:run}. The groups in case~(e) have a seed within $d_I$-distance $R$ of $x$ or of $y$ in the narrow band $I$. Each of the two balls of $d_I$-radius $4R$ around $x$ and $y$ meets seeds of at most $M_{\mathrm{pack}}$ groups~\cite[Proposition~6.6]{Ope26}, so success requires at most $2M_{\mathrm{pack}}$ coins. Part (ii) is the deterministic part of the proof of~\cite[Proposition~9.1(ii)]{Ope26}, case by case. In case~(a), \eqref{eq:chart-distance} gives the separation before the step and no change keeps it. In case~(c) both cells are available because the pair is eligible, and the kept cell raises $s$ at the chosen endpoint by a fixed amount for every value of the noises, while the other endpoint lies in the suppressed cell~\cite[Corollary~6.4]{Ope26}. In case~(d) the separating tip gives~(b) of Proposition~\ref{prop:ope}(ii)~\cite[Lemma~6.5]{Ope26}. In case~(e), either the earlier separation is kept, or, for every value of the noises, the kept group raises at the chosen endpoint the function that the secondary update raises, while every group acting near the other endpoint is suppressed~\cite[Lemma~8.2]{Ope26}. In case~(f), either \eqref{eq:chart-distance} gives the separation before the step and no change keeps it, or the increment separates the pair by Lemma~\ref{lem:increment}(iii) and \eqref{eq:chart-distance}.

For (iii), if case~(a) applies, the required mode has probability $1/4\ge p$. Otherwise both endpoints are interior in the same bands with probability at least $1/4$ over the shifts and origins. Given these, the mode, the sign and the coins are independent and uniform, so success has probability at least $\frac14\cdot\frac14\cdot\frac12\cdot2^{-2M_{\mathrm{pack}}}$, which is at least $p$.
\end{proof}

\begin{lemma}\label{lem:persist}
If a pair succeeds at its step, the cut measure $\mu$ of the final run satisfies $d_\mu(x,y)\ge b\,d(x,y)/8$.
\end{lemma}

\begin{proof}
Write $r=r_{k_{xy}}$. The later steps have scales at most $rQ^{-1},rQ^{-2},\dots$, so by Proposition~\ref{prop:ope}(i) they change the label set at any point by measure at most $Mr/(Q-1)<br/12$, using \eqref{eq:Q}. If the pair was separated by $br$ in one system, the final separation there is at least $br-2Mr/(Q-1)\ge br/2$, and the refinement of system~$A$ only increases distances. If it was separated by a tip, remove the labels whose membership changes later at $x$, at $y$ or at the tip. At least $br-3Mr/(Q-1)\ge br/2$ of the label measure remains, and each remaining label contributes $2$ to the integrand of the first integral in Lemma~\ref{lem:measure}~\cite[Lemma~3.2]{Ope26}. In both cases one of the two integrals in Lemma~\ref{lem:measure} is at least $br/2$, so $d_\mu(x,y)\ge br/4>b\,d(x,y)/8$.
\end{proof}

The next lemma is the deterministic part of the proof of~\cite[Proposition~9.2]{Ope26}. It uses three constants: $N$ bounds the number of candidates that can win on a small ball, $\Lambda=3/(0.09a_2)$ bounds the Lipschitz constants of these candidates along paths, and $q$ is the shortest length of an interval from which an offset or a noise is drawn.

\begin{lemma}\label{lem:candidates}
Let $0<\rho\le\rho_0$, let the ball of radius $\rho$ around $v$, in units of $r$, lie in one region of each system before a step of scale $r$, fix all choices of the step except the offsets and noises, and suppose that no end of a band lies within $\rho$ of $h(v)$. Then there is a list $\mathcal C(v,\rho)$ of at most $N$ functions, determined by these choices, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At most one function in the list, the old value of the raised function, has no offset or noise of its own. Every other function $F$ has an offset or noise $\alpha_F$ of its own, different functions having different ones, and $F(v)=F_0\pm\alpha_F$, where $F_0$ depends only on choices made before $\alpha_F$.
\item If every two functions in the list differ at $v$ by more than $2\Lambda\rho$, the ball lies in one region of each system after the step.
\item For two functions in the list, let $\alpha$ be the later of their own offsets or noises, or the only one if one of the functions is the old value. Given all choices before $\alpha$, the probability that the two values at $v$ differ by at most $2\Lambda\rho$ is at most $\beta_0(\rho)=4\Lambda\rho/q+\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
A step that is neither a main update nor a secondary update keeps all regions (Lemma~\ref{lem:increment}(ii)), and then the list is empty. Otherwise only the updated system can split the ball. Heights change along a path by at most its length, so without an end of a band within $\rho$ of $h(v)$ the ball lies in one component of a broad band and one of a narrow band, each processed or left alone as a whole.

The list must be known before the offsets and noises of the step are drawn, since the estimator below charges each comparison from then until its later noise is drawn. It is therefore read off the data of Lemma~\ref{lem:run}, not from the winners. In a main update, if the ball meets two cells, no proposal raises $s$ on it~\cite[proof of Proposition~9.2]{Ope26}, and if it lies in an unavailable or suppressed cell it is unchanged, so the list is empty. Otherwise the update replaces $s$ on the ball by $\max\{s,\min\{\tilde s,s_h\}\}$, and the list consists of $s$, the height branch $s_h$ and the formulas of $\tilde s$ introduced at the deepest node of the interpolation tree whose component contains the ball and at a bounded number of its nearest ancestors, at most $N_A+2$ functions. These include every formula of $\tilde s$ that can win on the ball~\cite[Lemmas~4.3 and~4.4]{Ope26}. In a secondary update only the kept groups act. The domain of a kept group is the set of points within $d_I$-distance $R$ of its admitted seeds, with $I$ the narrow band, and a kept group whose domain meets the ball without containing it does not raise the field there~\cite[proof of Proposition~9.2]{Ope26}. At most $M_{\mathrm{pack}}$ kept groups have a domain containing the ball. Each of them acts there by at most $N_B+2$ branches, namely its listed formulas, its height branch and, in a chart that is not ordered, its ordered branch, and the list consists of the old value of the raised function and the branches of these groups. In both cases each function is taken with the shift and sign with which it enters the update. Here $N_A$ and $N_B$ are the bounds of~\cite[Lemma~4.4]{Ope26} for the interpolations of the two systems, and $N=\max\{N_A+2,1+M_{\mathrm{pack}}(N_B+2)\}$.

For (i), the noise of a formula enters its value additively, and the rest of its value depends only on noises at shallower levels~\cite[Section~4.2]{Ope26}, which come earlier in our order. The offsets enter additively as well.

For (ii), every function in the list is $\Lambda$-Lipschitz along the shortest paths from $v$ to the points of the ball, which have length at most $\rho$ and stay inside the ball and the bands. Along such a path the difference of two functions changes by at most $2\Lambda\rho$, so if the values at $v$ differ pairwise by more than $2\Lambda\rho$, no two functions cross on the ball. The raised function equals at every point of the ball one function from the list and is continuous along these paths~\cite[Theorem~4.1 and proof of Proposition~9.2]{Ope26}, so the same function wins on the whole ball, and the ball stays in one region~\cite[Corollary~4.6 and proof of Proposition~9.2]{Ope26}.

For (iii), by (i) the value of the other function and $F_0$ are fixed once the choices before $\alpha$ are, so the bad values of $\alpha$ form an interval of length $4\Lambda\rho$. As $\alpha$ is uniform on a grid that divides an interval of length at least $q$ into $1/\eta$ equal parts, the probability is at most $4\Lambda\rho/q+\eta$.
\end{proof}

A step splits a ball only if an end of a band lies within $\rho$ of its center or two functions of its list come within $2\Lambda\rho$ at the center. The shift of the bands of width $a_i$ is uniform on $1/\eta$ equally spaced points, so an end of such a band lies within $\rho$ of a given height with probability at most $2\rho/a_i+\eta$. The probability that a step splits the ball is therefore~at~most
\[
  \beta(\rho)=\frac{2\rho}{a_1}+\frac{2\rho}{a_2}+2\eta+\binom N2\beta_0(\rho)\ \le\ C_1\rho\qquad\text{for }\rho\ge\eta,
\]
with $C_1=2/a_1+2/a_2+2+\binom N2(4\Lambda/q+1)$. Since none of the constants so far depends on $Q$, we can now choose $Q=2^m$ so large that
\begin{equation}\label{eq:Q}
  Q>\frac{2000}{R},\qquad\frac{20}Q<\rho_0,\qquad\frac{6M}{Q-1}<\frac b2,\qquad\frac{20C_1}{Q-1}<\frac12 .
\end{equation}
The first condition is used in Lemma~\ref{lem:increment}, the next two are those of~\cite[Section~9.3 and (43)]{Ope26}, and the last is used in the proof of Proposition~\ref{prop:bounded}.

A pair whose step is still to come must keep its ball, centered at its smaller vertex $x$, in one region until its step. For $k<k_{xy}$, the ball $B(x,20r_{xy})$ has radius $\rho_{xy,k}=20r_{xy}/r_k$ in units of $r_k$, and $20\eta\le\rho_{xy,k}\le\rho_0$ by the choice of $\eta$ and by \eqref{eq:Q}. Since $d(x,y)<2r_{xy}$, this ball contains $B(x,5r_{xy})\cup B(y,5r_{xy})$, so if it lies in one region of each system at the start of step $k_{xy}$, the pair is eligible there. Let $\mathcal I_k$ be the set of pairs with $k_{xy}\ge k$ whose ball lies in one region of each system at the start of step $k$. New charts are created inside old regions, so $\mathcal I_{k+1}$ consists of the pairs of $\mathcal I_k$ with $k_{xy}\ge k+1$ whose ball step~$k$ does~not~split.

During step $k$, after the choices $\chi$ made so far in the step, the estimator $\Psi(\chi)$ counts the pairs of the schedule as follows. A pair whose step is past contributes $w_{xy}d(x,y)\mathbf 1_{xy}$, where $\mathbf 1_{xy}=1$ if the pair was in $\mathcal I_{k_{xy}}$ and succeeded at its step, and $\mathbf 1_{xy}=0$ otherwise. A pair of $\mathcal I_k$ whose step is the current one contributes $w_{xy}d(x,y)\pi_{xy}(\chi)$, where $\pi_{xy}(\chi)$ is the conditional probability given $\chi$ that it succeeds. A pair of $\mathcal I_k$ whose step is still to come contributes $p\,w_{xy}d(x,y)$ times one minus a pessimistic estimate of the probability that its ball is split before its step, namely $\hat e_{xy}(\chi)$ for the current step plus $\beta(\rho_{xy,k'})$ for each later step $k'<k_{xy}$. A pair whose step is not past and whose ball has been split before step $k$ is not in $\mathcal I_k$ and contributes nothing.

The estimate $\hat e_{xy}(\chi)$ for the current step, with $\rho=\rho_{xy,k}$, has two parts. One is the conditional probability that an end of a band lies within $\rho$ of $h(x)$. The other charges the comparisons of two functions in the list $\mathcal C(x,\rho)$ of Lemma~\ref{lem:candidates}, which is defined once all choices before the offsets are made, provided that no end of a band lies within $\rho$ of $h(x)$. A comparison counts $\beta_0(\rho)$ until both of its values are determined, and afterwards it counts $1$ if the two values differ by at most $2\Lambda\rho$ and $0$ otherwise. While the list is not defined, this part is $\binom N2\beta_0(\rho)$. In symbols,
\[
\begin{aligned}
  \Psi(\chi)={}&\sum_{k_{xy}<k}w_{xy}d(x,y)\mathbf 1_{xy}
  +\sum_{\substack{\{x,y\}\in\mathcal I_k\\ k_{xy}=k}}w_{xy}d(x,y)\,\pi_{xy}(\chi)\\
  &+p\sum_{\substack{\{x,y\}\in\mathcal I_k\\ k_{xy}>k}}w_{xy}d(x,y)\Bigl(1-\hat e_{xy}(\chi)-\sum_{k<k'<k_{xy}}\beta(\rho_{xy,k'})\Bigr).
\end{aligned}
\]

Each term is computable in polynomial time. The sets $\mathcal I_k$ follow from the regions. The probability $\pi_{xy}(\chi)$ is an average over the at most $\eta^{-4}$ values of the shifts and origins not yet chosen, and for fixed shifts and origins it is, by Lemma~\ref{lem:success}(i), either $0$ or the product of the reciprocals of the numbers of values of the required choices not yet made. The probability of an end of a band near $h(x)$ is a fraction of the grid values of the shifts, and the list and the determined values are computed as in Lemma~\ref{lem:run}.

The algorithm for Proposition~\ref{prop:bounded} is now as follows. It selects a schedule with $W'\ge W/m$. For $k=1,\dots,L$, it makes the choices of step $k$ in the order above, giving each the value that maximizes $\Psi$, and at the end of the step computes the new run by Lemma~\ref{lem:run}. Finally it outputs the cut measure of Lemma~\ref{lem:measure}. There are polynomially many choices, each with polynomially many values, so the algorithm runs in time polynomial in the input size and $\Delta$.

\begin{proof}[Proof of Proposition~\ref{prop:bounded}]
We show that $\Psi$ never decreases and then compare its values at the start and at the end.

Within a step, $\pi_{xy}$ and the probability of an end of a band near $h(x)$ are conditional probabilities of fixed events, so each equals the average of its values after the next choice. The charge of a comparison changes only when the later of its two offsets or noises, or its only one, is chosen, and then its expected new value is at most $\beta_0(\rho)$ by Lemma~\ref{lem:candidates}(iii). When the list becomes defined, the second part drops from $\binom N2\beta_0(\rho)$ to $\beta_0(\rho)$ times the number of comparisons in the list, which has at most $N$ functions. So the expected value of $\hat e_{xy}$ after a choice is at most its value before, and since $\hat e_{xy}$ enters $\Psi$ with a nonpositive coefficient, the average of $\Psi$ over the values of the next choice is at least its present value. The chosen value does at least as well.

Now pass from the end of step $k$ to the start of step $k+1$, and take a pair in $\mathcal I_k$ with $k_{xy}>k$. If its ball was split, then by Lemma~\ref{lem:candidates}(ii) an end of a band lay within $\rho$ of $h(x)$ or two functions of the list came within $2\Lambda\rho$, so $\hat e_{xy}\ge1$ at the end of the step and the term of the pair was at most zero. Otherwise the pair lies in $\mathcal I_{k+1}$. If $k_{xy}=k+1$, its term was at most $p\,w_{xy}d(x,y)$, which by Lemma~\ref{lem:success}(iii), applied to the now eligible pair, is at most its new term $w_{xy}d(x,y)\pi_{xy}$. If $k_{xy}>k+1$, the charge $\beta(\rho_{xy,k+1})$ moves from the last sum to $\hat e_{xy}$, whose value at the start of step $k+1$ is at most $\beta(\rho_{xy,k+1})$. Pairs with $k_{xy}=k$ keep their terms, since $\pi_{xy}=\mathbf 1_{xy}$ at the end of their step for those in $\mathcal I_k$. Pairs with $k_{xy}\ge k$ outside $\mathcal I_k$ contribute zero before and after it.

At the start of step~$1$ every ball lies in the single region of each system, so $\mathcal I_1$ contains all pairs of the schedule. For a pair with $k_{xy}>1$, the estimate $\hat e_{xy}$ is then at most~$\beta(\rho_{xy,1})$,~and
\[
  \hat e_{xy}+\sum_{1<k'<k_{xy}}\beta(\rho_{xy,k'})\ \le\ \sum_{k'<k_{xy}}C_1\rho_{xy,k'}\ \le\ 20C_1(Q^{-1}+Q^{-2}+\dotsb)\ =\ \frac{20C_1}{Q-1}\ <\ \frac12
\]
by \eqref{eq:Q}. With Lemma~\ref{lem:success}(iii) for the pairs with $k_{xy}=1$, this gives $\Psi\ge pW'/2$ at the start. At the end of step $L$ every $\pi_{xy}$ equals $\mathbf 1_{xy}$ and the last sum is empty, so $\Psi=\sum w_{xy}d(x,y)\mathbf 1_{xy}\ge pW'/2\ge pW/(2m)$. By Lemma~\ref{lem:persist}, the output satisfies
\[
  \sum_{\{x,y\}}w_{xy}\,d_\mu(x,y)\ \ge\ \frac b8\sum w_{xy}d(x,y)\mathbf 1_{xy}\ \ge\ \frac{pb}{16m}\,W,
\]
and $d_\mu\le d$ by Lemma~\ref{lem:measure}. This proves Proposition~\ref{prop:bounded} with $\gamma_0=pb/(16m)$, and with it Proposition~\ref{prop:core}, Theorem~\ref{thm:main} and Corollary~\ref{cor:embedding}.
\end{proof}

\section*{AI Methodology Statement}
Following a complete workflow designed by the author, several AI models solved the problem studied in this paper and wrote the manuscript almost entirely on their own. The author set the research direction, guided the work at key stages, and takes full responsibility for the content.

\clearpage
\bibliographystyle{amsalpha}
\bibliography{bib/references}

\end{document}